\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor,fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\EE}{\mathbb E}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\avg}[1]{\langle #1\rangle}
\title{Forbidden and Realizable Allocation Exponents\\in Resonant Harmonic Prediction}
\author{Atsuo Sadahiro}
\date{13 December 2026\\\small Version 1.0.0-RC1}
\hypersetup{pdftitle={Forbidden and Realizable Allocation Exponents in Resonant Harmonic Prediction},pdfauthor={Atsuo Sadahiro},pdfsubject={Preprint release candidate v1.0.0-RC1},pdfkeywords={harmonic prediction, optimal recovery, integer allocation, resonance}}
\begin{document}
\maketitle
\begin{abstract}
We study fixed, nonadaptive selection of individual initial modal quadratures and allocation of integer repetitions for scalar prediction over the infinite horizon of a finite harmonic system. The measurement model is either independent Gaussian noise with a standard Gaussian prior, or deterministic noise constrained by one aggregate Euclidean ball after whitening, with a unit Euclidean state ball. For unshifted readouts, including repeated frequencies, a support-normal-form argument gives sharp global risk remainders and bounds the total repetition count on coordinates vanishing on the entire worst residual phase set: it is bounded in the Gaussian case and $O(B^{1/2})$ in the deterministic case, where $B$ is the repetition budget. This conclusion also holds for shifted readouts with even support budgets or pairwise distinct frequencies. With shifted repeated frequencies and an odd support budget, we construct, for each fixed $r\ge2$, a $2r-1$ mode system whose exact global integer optima require an auxiliary count asymptotic to a positive constant times $B^{1-1/(2r-1)}$ or $B^{1-1/(4r-2)}$, respectively. A signed-binomial trigonometric rigidity theorem classifies the optimal supports and identifies the unique nearest competing sign vector; its gap is asymptotic to $\sqrt{\pi r}4^{-r}$. The construction yields explicit subleading risk coefficients. These are fixed-model asymptotics, not a complete exponent classification, arbitrary-sensor result or experimental claim.
\end{abstract}

\noindent\textbf{Status.} Primarily AI-generated preprint release candidate. External expert review, formal verification and comprehensive priority assessment remain open.

\section{Problem and scope}\label{sec:model}
The information restriction is important. We may measure initial coordinates of $N$ modes, not arbitrary linear combinations of them. For mode $j$ the readout coefficients are
\[
 b_{j,Q}(\tau)=\sqrt{w_j}\cos(\omega_j\tau+\phi_j),\quad
 b_{j,P}(\tau)=\sqrt{w_j}\sin(\omega_j\tau+\phi_j),
\]
with $w_j,\omega_j>0$. The target is $b(\tau)^Tx$; the time-independent squared norm is $W=\sum_j w_j$. Write $p_i=b_i^2$ for a coordinate $i\in\{1,\ldots,2N\}$. Suprema are over the compact closure of the forward phase orbit, denoted $\mathcal P$ in squared-coordinate space; equivalently they are over $\tau\ge0$. The phase closure itself is a translate of a compact subgroup of the phase torus and is invariant under signed time translations. Repetitions refer to sensing the same initial preparation, not subsequent states along the dynamics.

Fix an integer $0\le k\le 2N$. A design consists of counts $n_i\in\mathbb Z_{\ge0}$ with $\sum_i n_i\le B$, support $S=\{i:n_i>0\}$ and $|S|\le k$; all individual coordinates are allowed. Each observation of $i$ has fixed positive variance or whitening scale $d_i$. In the Gaussian model, the prior is $x\sim\mathcal N(0,I)$ and independent errors have variances $d_i$. In the deterministic model $\|x\|\le1$ and the vector of all whitened errors in a design has Euclidean norm at most one. In particular this is \emph{one aggregate error constraint}, not a separate bound per repetition. The horizon is unknown at design time but may be used by the scalar estimator. No adaptivity to data is allowed.

Put $A_S(p)=\sum_{i\notin S}p_i$ and $F_S=\max_{p\in\mathcal P}A_S(p)$. For a fixed design the pointwise squared risks are
\begin{align}
 V(p,n)&=A_S(p)+\sum_{i\in S}\frac{p_i d_i}{d_i+n_i},\label{eq:G}\\
 R(p,n)&=\min_{0\le u\le1}\left[\frac{A_S(p)}{1-u}+\sum_{i\in S}\frac{p_i d_i}{(1-u)d_i+u n_i}\right],\label{eq:D}
\end{align}
where endpoint expressions use one-sided limits, omitting zero numerators. The first is posterior variance. The second is squared worst-case minimax error over all scalar estimators. We write $V^*(B),R^*(B)$ for the minimum over designs of the maximum over $\mathcal P$ of these respective quantities, and keep $k$ and all physical parameters fixed as $B\to\infty$ through integers.

We prove \eqref{eq:D} for completeness in the scalar case, within the broader centered two-hyperellipsoid optimal-recovery framework of Foucart and Liao \cite{FL}. The floor $F^*=\min_{|S|\le k}F_S$ represents irreducible missing-coordinate risk; the unshifted floor formula was obtained in the earlier coordinate-budget study \cite{PRED}. The new allocation statements concern risk \emph{above that floor} at high repetition budgets. They are distinct from saturation-deficit exponents in deterministic noise-threshold problems. For trigonometric extremal problems with different objectives, see e.g. \cite{GS}. The present signed-binomial problem has a prescribed coefficient library. Classical minimax variance design \cite{KW} and the rounding of approximate designs \cite{PR} are relevant background; our observation-coordinate library differs from the horizon-dependent target family, the Gaussian risk includes a prior, and the deterministic risk is not a classical variance criterion. The subleading count of a coordinate with zero limiting share is the issue here, not rounding a fixed positive-share design. No claim of priority over all related literature is made.

\begin{lemma}[Scalar deterministic formula]\label{lem:scalar}
Let $y=Lx+e$, $\|x\|,\|e\|\le1$, and $b^Tx$ be the target. Set $M=L^TL$, $G_u=(1-u)I+uM$. Its squared minimax error is $\min_{0\le u\le1}b^TG_u^{-1}b$ with endpoint limits.
\end{lemma}
\begin{proof}
For $0<u<1$, the inequality $(1-u)\|x\|^2+u\|y-Lx\|^2\le1$, after completing the square, bounds all feasible states by an ellipsoid of squared $G_u$-radius at most one centered at $G_u^{-1}uL^Ty$. Its scalar midpoint estimator has squared error at most $q(u)=b^TG_u^{-1}b$. Conversely, zero data allow both $x$ and $-x$ with $\|x\|,\|Lx\|\le1$. At an interior minimizer of $q$ with $b\ne0$, take $x=G_u^{-1}b/\sqrt{q(u)}$. Then $x^TG_ux=1$ and $q'(u)=-q(u)x^T(M-I)x=0$, so both constraints hold with equality and $b^Tx=\sqrt{q(u)}$. At $u=0$ the right derivative is nonnegative, giving $x^TMx\le\|x\|^2=1$. At $u=1$ with finite value, $b$ belongs to the range of $M$; using the inverse on this range, the left derivative is nonpositive and $\|x\|^2\le x^TMx=1$. If $b$ has a nonzero kernel component the endpoint limit is infinite, not a minimum. The case $b=0$ is trivial. With whitened repeated-coordinate measurements, $M=\operatorname{diag}(n_i/d_i)$, proving \eqref{eq:D}.
\end{proof}

\section{Critical-face coefficient}\label{sec:dual}
Fix a nonempty support and omit the subscript $S$ temporarily. The empty support has worst risk $W$ in both models and is handled directly without an allocation simplex. Define $\mathcal M=\{p\in\mathcal P:A(p)=F\}$, the critical set of maximum missing-coordinate risk. An observed coordinate is \emph{active} if $p_i>0$ at some point of $\mathcal M$; let $J$ be the active set. The inactive coordinates $S\setminus J$ vanish on the entire critical set, not merely at one horizon. Write
\begin{equation}\label{eq:C}
 C_S=\inf_{\beta_i>0,\ \sum_{S}\beta_i=1}\max_{p\in\mathcal M}\sum_{i\in S}\frac{d_i p_i}{\beta_i}
 =\max_{q\in Q}\left(\sum_{i\in S}\sqrt{d_i q_i}\right)^2,
 \quad Q=\conv\{p|_S:p\in\mathcal M\}.
\end{equation}
If $F<W$ then $C_S>0$. To prove the equality, maximize the square-root sum on the compact $Q$. A maximizer $q_*$ is positive on $J$: mixing in a point with a missing positive coordinate yields a gain of order $\sqrt t$ against an $O(t)$ loss on positive coordinates. On $J$ put $\beta_i^*=\sqrt{d_iq_{*i}}/\sum_J\sqrt{d_iq_{*i}}$. The directional derivative of the squared sum at its maximizer along $q-q_*$ is nonpositive; its gradient on $J$ is $d_i/\beta_i^*$. Hence $\max_Q\sum_J d_i q_i/\beta_i^*=C_S$. Cauchy--Schwarz gives the reverse inequality for any positive shares. Adding vanishing shares to the inactive coordinates proves the open-simplex infimum. This convexification applies to a \emph{linear} critical-set objective, not to finite-budget deterministic risk.

\begin{proposition}[Critical-set lower bounds]\label{prop:lower}
Assume $0<F_S<W$ and put $N_0=\sum_{S\setminus J}n_i$. For any design,
\[
 \max_{\mathcal P}V-F_S\ge \frac{C_S}{B-N_0+\sum_J d_i}.
\]
For designs with $\max_{\mathcal P}R-F_S\le K B^{-1/2}$, where $K>0$ is fixed, for sufficiently large $B$ there is a constant $a>0$ independent of the counts such that
\begin{equation}\label{eq:Dlower}
 \max_{\mathcal P}R-F_S\ge 2\sqrt{\frac{F_S C_S}{B-N_0+|J|a\sqrt B}}.
\end{equation}
\end{proposition}
\begin{proof}
On $\mathcal M$ use \eqref{eq:C} with the inflated counts $n_i+d_i$ to get the first bound. For D, at every critical point the minimizing $u$ satisfies $u\le K/(F_S\sqrt B)$ by the omitted term. Since measured mass is $W-F_S>0$, the measured term is bounded below by $d_{\min}(W-F_S)/(d_{\max}+u B)$; thus $u\ge c_0/\sqrt B$ for some $c_0>0$ uniformly for large $B$. Here extrema of $d$ are over the finite library. Choose $a=d_{\max}/c_0$. At those minimizers the denominator in \eqref{eq:D} is at most $u(n_i+a\sqrt B)$. Select a physical critical point maximizing $\sum_J p_i d_i/(n_i+a\sqrt B)$; by \eqref{eq:C} this maximum is at least $C_S/(B-N_0+|J|a\sqrt B)$. This point is chosen before its minimizing $u$. The omitted contribution is at least $F_S+F_Su$, so the arithmetic--geometric mean inequality proves \eqref{eq:Dlower}.
\end{proof}

\begin{proposition}[Leading terms for a fixed support]\label{prop:lead}
If $F_S<W$ then the integer optimum on that support has $V_S(B)=F_S+C_S/B+o(B^{-1})$. If $0<F_S<W$, $R_S(B)=F_S+2\sqrt{F_SC_S}/\sqrt B+o(B^{-1/2})$. For $F_S=0$ the deterministic leading term is $C_S/B$.
\end{proposition}
\begin{proof}
For fixed positive shares $\beta$, use rounded counts $n_i=B\beta_i+O(1)$, and put $L(p)=\sum_S d_i p_i/\beta_i$. Uniform expansion gives $V=A+B^{-1}L+O(B^{-2})$. For continuous $L$ on a compact domain, $\max(A+tL)=F+t\max_{\mathcal M}L+o(t)$: any sequence of maximizers has limit points in $\mathcal M$. Apply this and then infimize over $\beta$. For $F>0$ evaluate the deterministic expression at $u=a_0 B^{-1/2}$ with $a_0>0$ fixed. Its uniform expansion is $A+B^{-1/2}(a_0A+L/a_0)+O(B^{-1})$; optimize $a_0$ and the shares. Proposition \ref{prop:lower} supplies both lower bounds (take $N_0\ge0$). When $F=0$, $A\equiv0$ and $u=1$ gives the D upper bound; $R\ge V$ follows termwise because $d_i+n_i\ge (1-u)d_i+u n_i$. This proves the result including integer rounding. If $F=W$, both optimal worst risks are exactly $W$ (a critical point is fully unobserved, while ignoring the data gives risk $W$).
\end{proof}

\section{Prohibition under ordinary unshifted selection}\label{sec:prohibit}
Let $w_{(1)}\ge\cdots\ge w_{(N)}$ be the descending modal weights. For $0<F^*<W$ define $C^*=\min\{C_S: |S|\le k, F_S=F^*\}$. All constants in this section can depend on the finite fixed model.
\begin{theorem}[Global prohibition]\label{thm:forbid}
Suppose all $\phi_j=0$, and allow arbitrary positive frequencies, including repetitions. Then
\begin{equation}\label{eq:floor}F^*=W-\sum_{j=1}^{\lfloor k/2\rfloor} w_{(j)}.\end{equation}
If $0<F^*<W$, the global optimum satisfies
\begin{align}
 V^*(B)&=F^*+C^*/B+O(B^{-2}),\label{eq:VG}\\
 R^*(B)&=F^*+2\sqrt{F^*C^*}/\sqrt B+O(B^{-1}).\label{eq:RD}
\end{align}
Every exact global optimum eventually uses a floor- and coefficient-minimal support. On its critical-inactive coordinates the total count is $O(1)$ in G and $O(\sqrt B)$ in D. The same conclusions hold for arbitrary shifts when $k$ is even or all frequencies are pairwise distinct.
\end{theorem}
\begin{proof}[Proof of the floor and normal form]
For a support, modes are completely observed, completely omitted, or singly observed. A single omission of weight $a$ contributes $a(1+\sigma\cos\lambda\tau)/2$, with $\sigma=\pm1$ and $\lambda=2\omega$. Match opposite-sign singles at equal frequencies and replace each such pair of weights $a\ge b$ by the complete heavier observed pair and complete lighter omission. The old residual exceeds the new one pointwise by $(a-b)f(\tau)$ with $f$ the omitted squared sinusoid of the heavier single. Cardinality stays fixed.

For the reduced support let $p_0$ be the number of complete pairs, $s$ the number of singles, $U$ the completely omitted mass, and $V_0$ the total single weight. The residual has form $U+V_0/2+\sum_\lambda A_\lambda\cos(\lambda\tau)/2$, each $A_\lambda$ a sum with one sign. If $s=2h$, time averaging bounds its supremum below by $U+V_0/2$, at least $U$ plus the sum of the $h$ lightest single weights. If $s=2h+1$, let $L$ be the largest single frequency and $u_0$ the smallest single weight. Sampling $\tau_m=(\psi+2\pi m)/L$ at maxima of the $L$ term annihilates every lower positive frequency in the Ces\`aro average (geometric sums), and yields supremum at least $U+(V_0+|A_L|)/2\ge U+(V_0+u_0)/2$. Sorting the single weights shows that this is at least $U$ plus the $h+1$ lightest single weights. In both cases fully observing the $p_0$ complete pairs and the $h$ heaviest singles would have no larger residual. As $p_0+h\le\lfloor k/2\rfloor$, this proves the floor lower bound. The heaviest complete pairs attain it. The empty single case is immediate.

For a floor-minimal support all inequalities above, including those after exchanges, must be equalities. If the reduced $s$ is even, equality of supremum and mean implies the cosine sum vanishes: a nonnegative bounded gap of zero time mean has zero mean square, and distinct frequency exponentials are orthogonal in this mean. Thus $s=0$ after reduction. The old residual is at least the reduced constant $F^*$ and at most $F^*$, so it too is constant.

If $s$ is odd, $|A_L|=u_0$ forces exactly one remaining single at $L$. Equality in the sampling lower bound forces all sampled residuals to be global maxima. Indeed the sampled nonnegative gap has zero Ces\`aro mean and hence zero mean square; grouping equal sample phase factors and applying orthogonality of distinct factors proves that every grouped coefficient vanishes. At positive sample times the derivative of the residual vanishes as well. For lower signed frequencies $-L<\nu<L$, $\nu\ne0$, each equivalence class modulo $L$ has at most two members and none belongs to the zero class. For the phased complex coefficients $c_\nu$, the sampled values and derivatives give $\sum c_\nu=\sum \nu c_\nu=0$ in each class. The one- or two-column Vandermonde system is injective, so every lower coefficient vanishes. There is only one remaining single. Undo the equal-weight exchanges, retaining only strict exchanges, to obtain a support $S'$ of the same size whose residual is the reduced constant or constant plus a single squared sinusoid. Its critical set is contained in that of the old support. At every new critical point the difference of residuals is zero, so each term $(a-b)f$ of a strict exchange is zero. Both the newly observed heavy coordinate and the removed light observed coordinate have mass zero there. Common coordinates have unchanged masses and scales. Equation \eqref{eq:C} implies $C_{S'}\le C_S$. This also explains why unequal measurement scales do not invalidate the exchange argument.

For arbitrary phase shifts and even $k$, the average alone proves \eqref{eq:floor} by the even-budget weight comparison (equivalently the $k$ largest coordinate-average masses are the two copies of each of the $k/2$ largest $w_j/2$). Equality forces the residual constant. For shifted pairwise distinct frequencies, the odd-support sampling proof needs no exchanges: the largest single has amplitude its own weight, and the sampled value/derivative argument works with phase factors absorbed into $c_\nu$. It gives the same normal form. This proves the stated floor and support reduction in every claimed case.
\end{proof}
\begin{proof}[Proof of the remainders and count prohibition]
Choose a floor- and coefficient-minimal support and use the normal form above (which cannot decrease $C^*$). Put $g=F^*-A$. Either $g\equiv0$, or it is a positive constant times a squared sinusoid measuring displacement from a critical phase. In the latter case each phase can be moved by signed time translation of magnitude $O(\sqrt g)$ to the critical set. Bounded derivatives then give active mass changes $O(\sqrt g)$ and inactive masses $O(g)$ (the underlying amplitude vanishes at that shifted point). The constant case has no inactive coordinates, since every individual sinusoid is positive somewhere.

For G allocate large fixed integer counts to inactive coordinates so that their combined measured term is at most $g/2$. On active coordinates allocate the remaining budget according to the shares in \eqref{eq:C}, with bounded rounding. Uniformly in the phase the resulting risk is at most
\[
 F^*+C^*/B-g/2+O(\sqrt g/B)+O(B^{-2}).
\]
Completing the square in $\sqrt g$ proves the upper remainder. For D evaluate \eqref{eq:D} at $u=\sqrt{C^*/F^*}/\sqrt B$. Assign inactive coordinates sufficiently large constant multiples of $\sqrt B$ repetitions so their combined contribution is at most $g/2$, and allocate the remaining active budget by the same shares. The uniform upper bound becomes $F^*+2\sqrt{F^*C^*}/\sqrt B-g/2+O(\sqrt g/\sqrt B)+O(B^{-1})$. Completing the square again proves the upper remainder. This is evaluation at a feasible multiplier, not an exchange of the maximum over phase with its minimum.

There are finitely many supports, so every optimum eventually minimizes the floor. Proposition \ref{prop:lead} then forces coefficient minimality by the positive gap between finitely many different coefficients. Compare Proposition \ref{prop:lower} on those supports with the two upper bounds: the inflated active budgets $B-N_0+O(1)$ in G and $B-N_0+O(\sqrt B)$ in D must respectively be at least $B-O(1)$ and $B-O(\sqrt B)$ (invert the positive reciprocal or square-root bounds). This proves both matching lower remainders and the count bounds. The same argument applies to designs within the stated remainder orders of optimum, not to arbitrary designs achieving only the leading order.
\end{proof}

\section{An all-order shifted construction}\label{sec:family}
For each fixed integer $r\ge2$, take $N=k=2r-1$, all $w_j=d_i=1$, one low mode of frequency $\omega_0$ with shift zero, and for each $j=2,\ldots,r$ a pair of modes of frequency $j\omega_0$ with shifts $\pm\phi_j$. Define
\begin{equation}\label{eq:binom}
 H_r=\binom{2r}{r-1},\quad a_j=\frac{\binom{2r}{r-j}}{H_r},\quad s_j=(-1)^{j+1},\quad c=\frac{r+1}{2r},\quad \cos(2\phi_j)=\frac{s_j a_j}{2}.
\end{equation}
The angles can be chosen in $(0,\pi/2)$ because $a_j\le1$. Put $\theta=\omega_0\tau$, $z=\sin^2\theta$. For the all-momentum support, the Laurent binomial identity
\[
 (2-X-X^{-1})^r=\sum_{j=-r}^r(-1)^j\binom{2r}{r-j}X^j
\]
at $X=e^{2i\theta}$ gives
\begin{equation}\label{eq:contact}
 A=F-Dz^r,\quad F=N/2+c/2,\qquad D=4^{r-1}/H_r.
\end{equation}
This has contact order $2r$ at $\theta=0$ modulo $\pi$. The low observed mass is $z$ and the high observed masses at criticality are $h_j=(1-s_j a_j/2)/2>0$, twice for each $j$. The paired masses are interchanged under $\theta\mapsto-\theta$. A second support is obtained by translating $\theta$ by $\pi/2$, exchanging observed coordinate type at every odd frequency index. Call these two the target supports.

\begin{theorem}[Global support classification]\label{thm:support}
For every $r\ge2$ the two target supports, and no others, minimize $F_S$ among all supports of size at most $N$. Consequently for sufficiently large $B$ every global optimum of either noise model uses a target support.
\end{theorem}
\begin{proof}[Reduction to a signed-binomial polynomial]
A smaller support has average omitted mass at least $r>F$. For a support of size $N$, write $f(t)=2(A-N/2)$ with $t=2\theta$. It is a real zero-mean trigonometric polynomial. Each singly observed mode supplies a phasor of modulus one; each high pair with both singles of the same coordinate type supplies modulus $a_j$, with opposite types supplies modulus $\sqrt{4-a_j^2}$, with exactly one single supplies modulus one, and without singles supplies zero. These follow by adding or subtracting $e^{\pm2i\phi_j}$. The number of singly observed modes is odd.

Suppose $c'=\max f\le c$. If a nonzero phasor exists then $c'>0$ by zero mean. The density $(c'-f)/(2\pi c')$ defines a probability measure. Its $j$th complex moment has modulus equal to the phasor amplitude at $j$ divided by $2c'$, so opposite-type high pairs are excluded since $\sqrt{4-a_j^2}/2>\sqrt3/2>c$. For $|Z|=1$, rotation to make $\EE Z$ real and Jensen's inequality give $|\EE Z^2|\ge2|\EE Z|^2-1$. If a high pair has exactly one single, let $l\ge2$ be the largest such index. The moment inequality with $Z=e^{ilt}$ requires the phasor at $2l$ to have amplitude at least $1/c'-2c'\ge1/c-2c$. It has amplitude at most $a_{2l}$ if $2l\le r$, and zero otherwise. For $r\ge3$, $1/c-2c=(r^2-2r-1)/(r(r+1))>0$ and
\[
 1/c-2c-a_3=\frac{5r^3-4r^2-19r-6}{r(r+1)(r+2)(r+3)}>0,
\]
where the numerator at $r=3+u$ equals $5u^3+41u^2+92u+36$. As $a_{2l}\le a_3$ whenever $2l\le r$, this is impossible. For $r=2$ use two antipodal samples of $t$ where the high singleton phasor attains one: the low term averages to zero, so $c'\ge1$. Thus high singletons are excluded for all $r$.

The odd number of singles now forces the low mode to be singly observed. Normalize its sign by translating $t$ by $\pi$ if necessary. The remaining possibilities reduce to
\begin{equation}\label{eq:sign} f_e(t)=\cos t+\sum_{j=2}^r e_j a_j\cos jt,\qquad e_j\in\{-1,0,1\}.\end{equation}
The next section proves that only $e=s$ can satisfy $\max f_e\le c$. Each high coefficient in this vector is nonzero, so every high pair is doubly singly observed with the specified common coordinate type. Undoing normalization gives exactly the two target supports. Finally, every other support has a strictly larger floor, and Proposition \ref{prop:lead} ensures convergence to the target floor with increasing budget. This establishes eventual global selection.
\end{proof}

\section{Signed-binomial rigidity and exact gap}\label{sec:rigidity}
\begin{theorem}[Rigidity and nearest sign competitor]\label{thm:sign}
For the coefficients \eqref{eq:binom}, the minimum of $\max_t f_e(t)$ in \eqref{eq:sign} is $c$ and its unique minimizing sign vector is $s$. Define $\Delta_r=\min_{e\ne s}(\max f_e-c)$. The unique sign vector attaining this gap agrees with $s$ up to $r-1$ and has $e_r=0$. For even $r$, $\Delta_r=a_r=1/H_r$. For odd $r$,
\begin{equation}\label{eq:oddgap}
 \Delta_r=a_r\max_{0\le t\le \pi/r}\left[-\cos rt-\tfrac12(2-2\cos t)^r\right].
\end{equation}
The latter maximum is unique on the indicated interval; $x=\cos t$ satisfies $U_{r-1}(x)=(2-2x)^{r-1}$ in $(\cos(\pi/r),1)$, where $U$ is the Chebyshev polynomial of the second kind. In particular,
\begin{equation}\label{eq:gapbounds} a_r/2\le\Delta_r\le a_r,\qquad \Delta_r\sim \sqrt{\pi r}\,4^{-r}.\end{equation}
\end{theorem}
\begin{proof}
The binomial identity yields $g_0(t)=c-f_s(t)=|1-e^{it}|^{2r}/(2H_r)\ge0$, with equality at zero. For a different vector let $j\ge2$ be the first defect, $b_l=(e_l-s_l)a_l$. Then $|b_j|\ge a_j$ with sign $(-1)^j$, and $|b_l|\le2a_l$ for $l>j$. First we give strict positive bounds on $\max(f_e-c)$.

\emph{Low defect indices.} If $j$ is even and $2j\le r$ take $Q=|1+e^{it}|^{2j}$; if $j$ is odd and $2j<r$ take $Q=|1+e^{it}|^{2j-2}|1-e^{it}|^2$. These nonnegative polynomials have degree $j$ and coefficients at $\pm j$ equal to $+1$ and $-1$, respectively. Averaging against $Q$ annihilates all later defects, hence
\[
 \avg{(f_e-c)Q}\ge a_j(1-R_j),\quad R_j=\avg{g_0 Q}/a_j.
\]
Here averages use normalized circle measure. The beta integral
\[
 \avg{|1-e^{it}|^{2p}|1+e^{it}|^{2q}}=\frac{(2p)!(2q)!}{p!q!(p+q)!}
\]
follows by substituting $t/2$ and integrating powers of sine and cosine. For even $j$, $R_j=\binom{2j}{j}/(2\binom{r}{j})\le1/2$. For odd $j$, this expression is multiplied by $(2r+1)/(2j-1)$; it decreases with $r\ge2j+1$ since its successive ratio is $((2r+3)/(2r+1))((r+1-j)/(r+1))<1$. At $r=2j+1$ its value is $(4j+3)(j+1)/(2(2j+1)(2j-1))\le6/7$, as $(j-3)(20j+11)\ge0$. Also $\avg Q=\binom{2j}{j}$ in the even case and $\binom{2j}{j}/(2j-1)$ in the odd case. Thus the maximum is at least $a_j/(2\avg Q)$ or $a_j/(7\avg Q)$, respectively. These bounds strictly exceed $a_r$ because $a_j/a_r=\binom{2r}{r-j}\ge\binom{2r}{j}\ge2^j\binom{2j}{j}$ in this range (monotonicity and product ratios); $2^{j-1}>1$ for even $j\ge2$, and $2^j(2j-1)/7>1$ for odd $j\ge3$.

\emph{High defect indices.} In the remaining cases $2j\ge r$. The decreasing ratios $a_{l+1}/a_l=(r-l)/(r+l+1)$ imply
\begin{equation}\label{eq:tail} 2\sum_{l>j}a_l/a_j\le2(r-j)/(2j+1)\le r/(r+1).\end{equation}
For even $j$ evaluate at $t=0$ to obtain gap at least $a_j/(r+1)$. For odd $j$ evaluate at $t=\pi/j$. If $j\ge5$, $\pi<4$ and $2-2\cos t\le t^2$ give $g_0(\pi/j)/a_j\le(16/25)^r/2\le1/(2(r+1))$: the latter holds at $r=5$ and decreases after multiplication by $r+1$. If $j=3$ only $r=3,4,5,6$ are possible in this range, and the respective bounds after tail subtraction are $1/2,5/7-1/16,3/7-1/90,1/7-1/440$, each at least $1/(2(r+1))$. Thus the odd-index gap is at least $a_j/(2(r+1))$. For $j\le r-2$, $a_j/a_r\ge\binom{2r}{2}=r(2r-1)$, making this common bound strictly greater than $a_r$ (such cases have $r\ge4$). At $j=r-1$ even, the even bound gives $2ra_r/(r+1)>a_r$. At $j=r-1$ odd there is just one later coefficient, of magnitude at most $2a_r$, so the gap at $\pi/j$ is at least $(2r-2-r/(r+1))a_r$ for $j\ge5$; for $r=4,j=3$ it is at least $(8-2-8/16)a_r$. Both exceed $a_r$.

We have excluded every first defect before $r$ as a nearest competitor. If $j=r$ even, the gap is $m a_r$, $m=1$ or $2$, attained at zero. If $j=r$ odd the objective is $a_r[-m\cos rt-(2-2\cos t)^r/2]$. For $m=2$ evaluation at $\pi/r$ exceeds $a_r$ because $2-2\cos(\pi/r)\le1$. For $m=1$ the maximum is at most $a_r$ and at least $a_r/2$ by the same evaluation. Evenness and periodicity restrict $t$ to $[0,\pi]$; points beyond $\pi/r$ cannot improve on the value at $\pi/r$ by monotonicity of $2-2\cos t$. On the open interval $(0,\pi/r)$ the derivative of the scaled objective is $r\sin t[U_{r-1}(\cos t)-(2-2\cos t)^{r-1}]$. The first term in the brackets strictly decreases from $r$ to zero, since $U_{r-1}(x)=2^{r-1}\prod_{m=1}^{r-1}(x-\cos(m\pi/r))$ is strictly increasing above its largest root. The second strictly increases from zero. The unique crossing proves \eqref{eq:oddgap} and uniqueness. In particular $1-(2-2\cos(\pi/r))^r/2\le\Delta_r/a_r\le1$ for odd $r$. The subtracted term tends to zero (bounded by $(\pi/r)^{2r}/2$). Stirling's formula now proves \eqref{eq:gapbounds}. This argument treats all orders without finite enumeration.
\end{proof}

\begin{theorem}[Exact physical support gap]\label{thm:physgap}
For every $r\ge2$ in the family of Section \ref{sec:family}, the minimum floor difference between a non-target support and a target support is $\Gamma_r=\Delta_r/2$. For $r\ge3$ exactly four physical supports attain this gap; for $r=2$ exactly fifteen do. Thus $\Gamma_r\sim\sqrt{\pi r}\,4^{-r}/2$. With $n=\lfloor B/N\rfloor$, sufficient conditions for all global optima to use target supports are $n>4NH_r$ for G and $n>\max(4,(12NH_r)^2)$ for D.
\end{theorem}
\begin{proof}
First let $r\ge3$. The highest coefficient can be deleted physically by replacing its two singles by a completely observed mode and a completely unobserved mode. This preserves cardinality and mean, proving $\Gamma_r\le\Delta_r/2\le a_r/2$. For the opposite inequality consider any support within $a_r/2$ of $F$. A smaller support is impossible since $r-F=(1-c)/2>a_r/2$ for $r\ge3$. Thus $c'\le c+a_r\le11/15<\sqrt3/2$, excluding opposite high pairs by the previous moment argument. At $r=3$ a high singleton has no higher multiple, so averaging its maximal samples gives $c'\ge1$. For $r\ge4$, put $m_r=1/c-2c-a_3$. Direct clearing of denominators shows $m_r>1/(2r)$: the difference has numerator $9r^3-14r^2-49r-18$, positive since at $r=4+u$ it is $138+271u+94u^2+9u^3$. Also $H_r\ge\binom{2r}{3}>12r$ because $(2r-1)(2r-2)>36$. Hence $m_r>6a_r$. The decreasing function $H(x)=1/x-2x$ has derivative of magnitude at most six for $x\ge c\ge1/2$. Therefore if a high singleton exists, $H(c')\ge H(c)-6a_r>a_3$ (monotonicity suffices if $c'<c$). Its largest index violates the moment inequality of Section \ref{sec:family}. All such supports reduce to \eqref{eq:sign} and non-targets have gap at least $\Delta_r/2$ by Theorem \ref{thm:sign}. The nearest sign vector is unique after low-sign normalization; its sole zero coefficient is the highest one. There are two low-sign choices, and at the highest frequency either of its two modes can be completely observed while the other is omitted. These yield four distinct physical supports and exhaust the equality cases for $r\ge3$.

For $r=2$, $N=k=3$, $c=3/4$, $a_2=1/4$, $F=15/8$. Supports of size less than two have mean omitted mass strictly above two. A size-two support has mean two, with equality of maximum and mean only if the residual is constant. Two singly observed modes cannot cancel their phasors: distinct frequencies cannot cancel, and the shifted equal-frequency pair has nonzero sum and difference. Thus precisely the three fully observed pairs give floor two at size two. A size-three support with one single and one complete pair has floor two (twelve choices). A size-three support with three singles of opposite high types has highest phasor amplitude $\sqrt{4-a_2^2}=\sqrt{63}/4$; the average at its two maximal samples annihilates the low term, so $\max f\ge\sqrt{63}/4>1$. With equal high types, normalization leaves $f=\cos t\pm a_2\cos 2t$. The minus sign is the target; the plus sign has maximum at zero, $5/4>1$. Hence the exact non-target floor is two, attained by the fifteen supports just counted, and $\Gamma_2=1/8=\Delta_2/2$.

To get the sufficient budgets, assign $n$ repetitions to each target coordinate. Then $V\le F+N/(1+n)$ uniformly, and for $n\ge4$, evaluating D at $u=n^{-1/2}$ gives $R\le F+3N/\sqrt n$ using $1/(1-u)\le1+2u$. Since $\Gamma_r\ge a_r/4$, the conditions in the theorem ensure these risks are below every non-target floor. They are conservative sufficient conditions, not minimum budgets.
\end{proof}

\begin{remark}[Sharper sufficient budgets for the smallest family]
For $r=2$ give every target coordinate $n=\lfloor B/3\rfloor$ repetitions. With $W=3$, $F=15/8$, $P=W-F=9/8$, the Gaussian worst risk is exactly $F+P/(1+n)$, less than two if $n\ge9$. For D the pointwise expression at equal counts is monotone in the omitted mass for every $u\in[0,1)$, so its minimum also is monotone; the worst phase has omitted mass $F$. The zero-data radius in Lemma \ref{lem:scalar} is the maximum of $\sqrt F\sqrt{1-s^2}+\sqrt P s$ over $0\le s\le 1/\sqrt n$ (the measured state norm). For $n\ge3$ the unconstrained maximum is outside that interval; hence the squared radius is $(\sqrt{F(1-1/n)}+\sqrt{P/n})^2$. It is below two exactly when $(n+6)^2>540(n-1)$, or $n\ge527$ among integers $n\ge3$. Thus $B\ge27$ in G and $B\ge1581$ in D suffice for target selection by equal counts. The next proposition sharpens the Gaussian threshold; the D bound is not claimed minimal.
\end{remark}

\begin{proposition}[Finite Gaussian selection threshold for the smallest family]\label{prop:finite7}
For $r=2$ and the unit weights and scales of Section \ref{sec:family}, every exact global Gaussian optimum uses a target support for every integer $B\ge7$. At $B=6$ no target support is optimal. Thus seven is the smallest eventual threshold (not a claim about every smaller budget).
\end{proposition}
\begin{proof}
On the all-momentum support, allocate $a$ to the low mode and $m$ to each high coordinate. The other target is equivalent by phase translation. At $z=\sin^2\theta$ the two high masses sum to $9/8-z+z^2$, so the worst risk is the exact quadratic maximum
\begin{equation}\label{eq:equalhigh}
 U(a,m)=\max_{0\le z\le1}\left[\frac{15}{8}+\frac{9}{8(m+1)}+\left(\frac1{a+1}-\frac1{m+1}\right)z-\frac{m}{m+1}z^2\right].
\end{equation}
At $B=6$, fixing the integer low count $a$ and averaging the high counts cannot increase the worst risk: it is convex in those counts and invariant under exchanging them by reflection. With unused budget filled on the same support, a lower bound for any target is therefore $\min_{a=1,2,3,4}U(a,(6-a)/2)=177/80$. A non-target measuring $(Q_2,P_2,Q_3)$ with counts $(4,1,1)$ has risk $21/10+\sqrt{79}/80<177/80$; this follows by taking the amplitude of its single doubled-phase Fourier term. For $B\ge21$ the feasible target allocation $(3,9,9)$ has risk $319/160<2$, below the non-target floor in Theorem \ref{thm:physgap}.

For the remaining fourteen budgets, $7\le B\le20$, we give a finite exact certificate (the accompanying standard-library Python audit reproduces all comparisons). For each $B$ choose $a=B-2m>0$ and integer $m\ge1$ minimizing \eqref{eq:equalhigh} among such choices. All maxima are rational, using the clipped quadratic vertex. For each non-target support $S$ of size $1,2,3$ enumerate all positive integer counts summing to $B$. At physical phases $t=2\theta$ use
\[
 (x,y)=(\cos t,\sin t)=\pm\left(\frac{1-u^2}{1+u^2},\frac{2u}{1+u^2}\right),\quad u=j/64,\quad -64\le j\le64.
\]
The low masses are $(1\pm x)/2$. The high masses are $(1\pm\cos(2t\pm2\phi_2))/2$, with $\cos(2\phi_2)=-1/8$ and $\sin(2\phi_2)=\sqrt{63}/8$. Enclose $\sqrt{63}$ by consecutive rational multiples of $10^{-12}$ using integer square root, and round each resulting upper mass bound $p_i^+$ upward to a multiple of $10^{-9}$. For any such phase,
\[
 \max V\ \ge\ 3-\sum_{i\in S}\frac{n_i}{1+n_i}p_i^+.
\]
The maximum of these certified lower bounds over the 258 phase entries is strictly above the chosen $U(a,m)$ for every enumerated non-target design. There are 22,869 such designs across these budgets, including translated or reflected copies. In particular, the smallest certified gap across all comparisons is greater than $1/600$; no approximation to the continuous maximum is used as an upper bound. The phase grid only supplies lower witnesses. Empty support has risk three, and unused budget can be filled on any nonempty support without increasing the risk. The per-budget integer counts, rational maxima and witness margins are recorded in the separate reproducibility certificate. This completes the finite comparison. The result does not determine the exact optimal risk or counts for all finite budgets.
\end{proof}

\section{Sharp fractional allocation asymptotics}\label{sec:asymp}
In the family of Section \ref{sec:family}, define the positive constants
\begin{equation}\label{eq:constants}
\begin{gathered}
 C=\left(2\sum_{j=2}^r\sqrt{h_j}\right)^2,\quad
 v_G=1,\quad v_D=\sqrt{C/F},\\
 x_v=(r D v C^{r-1})^{-1/(2r-1)},\quad K_v=\frac{(2r-1)C x_v}{r v}.
\end{gathered}
\end{equation}
\begin{theorem}[Arbitrary-order realization]\label{thm:realize}
For each fixed $r\ge2$ in the shifted family, every exact global integer optimum eventually uses one of the two target supports. The count $n$ on the low mode satisfies
\begin{align}
 n_G&\sim x_1 B^{1-1/(2r-1)}, & n_D&\sim x_{v_D} B^{1-1/(4r-2)}.\label{eq:count}
\end{align}
Each high coordinate at frequency index $j$ has limiting budget fraction $\sqrt{h_j}/(2\sum_{l=2}^r\sqrt{h_l})$. Moreover
\begin{align}
 V^*(B)&=F+C/B+K_1 B^{-2r/(2r-1)}+o(B^{-2r/(2r-1)}),\label{eq:sharpG}\\
 R^*(B)&=F+2\sqrt{FC}/\sqrt B+K_{v_D}B^{-r/(2r-1)}+o(B^{-r/(2r-1)}).\label{eq:sharpD}
\end{align}
\end{theorem}
\begin{proof}
By Theorem \ref{thm:support} it suffices eventually to consider a target; the translated target is equivalent. Put $t=B^{-1}$ for G and $t=B^{-1/2}$ for D, $\delta=t^{1/(2r-1)}$, and $v=v_G$ or $v_D$. Then $\delta^{2r}=t\delta$. There are $H=2r-2$ high coordinates. Their squared sum of square roots, denoted $C(z)$, satisfies $C(z)=C+O(z)$ near $z=0$: their masses are positive there and paired by reflection, making the sum analytic and even in $\theta$ near zero. For clarity, the uniform estimate $C(z)=C+O(z)$ is needed only in a fixed neighborhood of the critical phase: there the square roots have bounded derivatives and reflection exchanges the two high masses, so Taylor's theorem bounds the even sum by $O(\theta^2)=O(z)$. Constants can depend on $r$ but not on $B$, the witness in a bounded rescaled interval, or the count allocation. For any count allocation, if $M$ is the total high count, Cauchy--Schwarz bounds the high contribution below by $C(z)/(M+H)$ for G and $C(z)/(uM+H(1-u))$ for D, at each multiplier $u$. For lower bounds we may replace $M$ by $B-n$.

\emph{Upper construction.} Fix $x>0$, round $n=xB\delta$ to an integer, and round the remaining high counts in proportions $\sqrt{h_j}$ (equal within each pair up to bounded rounding). All high shares are positive. At $z=0$ the high contribution is $C/(B-n)+O(B^{-2})$ for G and $C/[u(B-n)]+O(t^2)$ for D at $u=vt$. Its variation from $z=0$ is $O(tz)+O(t/B)$ uniformly: equal-pair denominators allow use of their mass sum, a polynomial in $z$; bounded rounding produces the second term. In D the omitted contribution is at most $F+Fvt-Dz^r+O(t^2)$ by \eqref{eq:contact}. The auxiliary low contribution is $(1+o(1))tz/(v x\delta)$. The baseline is $F+Ct$ for G or $F+2\sqrt{FC}t$ for D. Diversion of high counts costs $(C/v)x t\delta+o(t\delta)$. Write $z=\delta^2 y$; the deficit $Dz^r$ becomes $D t\delta y^r$. Dividing the excess over baseline by $t\delta$ bounds the limiting upper coefficient by
\begin{equation}\label{eq:L} L_v(x)=Cx/v+\max_{y\ge0}(-Dy^r+y/(vx))
 =Cx/v+(r-1)D(1/(rDvx))^{r/(r-1)}.\end{equation}
More explicitly, the rescaled upper envelope is $-Dy^r+(1/(vx)+o(1)+O(\delta))y+Cx/v+o(1)$ on $0\le y\le\delta^{-2}$. Because $r\ge2$ and $D>0$, outside a fixed compact interval its negative degree-$r$ term dominates the bounded linear coefficient. Its maximum therefore converges to the stated maximum on $[0,\infty)$, rather than relying on a local Taylor expansion at an unknown maximizer. All rounding and $O(t^2)$ errors are $o(t\delta)$. In D, the chosen $u$ only bounds the pointwise minimum above.

\emph{Localization.} Consider an exact optimum (or one within $o(t\delta)$ of it). The construction bounds its risk by baseline plus $O(t\delta)$. At $z=0$ the G lower bound $F+C/(B-n+H)$ forces $n=O(B\delta)$. For D use the phasewise Cauchy lower expression, at its own minimizing $u$, which must obey $u=\Theta(t)$ and $B-n=\Omega(B)$. Indeed its value is bounded above by the actual optimum risk, hence by $F+K t$ for a fixed $K>0$. The positive omitted term yields $u\le Kt/F$, and the high term then requires $u(B-n)+H\ge C/(Kt)$. Since $B=t^{-2}$, this gives both $u\ge c_0 t$ and $B-n\ge c_1 B$ for positive constants $c_0,c_1$ at large $B$. The same argument holds at bounded rescaled witnesses, replacing $F,C$ by $F-Dt\delta y^r,C(\delta^2 y)$, which remain positive and uniformly separated from zero. Since
\begin{align*}
 F/(1-u)+C/[u(B-n)+H(1-u)]
 &\ge F+Fu+C/[u(B-n)+H]\\
 &\ge F+2\sqrt{FC/(B-n)}-FH/(B-n),
\end{align*}
comparison with the upper construction also forces $n=O(B\delta)$ in D. For both models test the physical phase $z=\delta^2$. The omitted deficit is $O(t\delta)$, the change in $C(z)$ is $O(\delta^2)$, and in D the minimizing multiplier of the lower expression remains $\Theta(t)$ by the same positive-term estimates. The high and omitted terms alone are bounded below by baseline minus $O(t\delta)$ (use the preceding estimates with $F-D\delta^{2r}$ and $C(\delta^2)$ in place of $F,C$). Therefore the low term is at most $O(t\delta)$. Its numerator $\delta^2$ and denominator $1+n$ or $1-u+un$ imply $n=\Omega(B\delta)$, using $u=O(t)$ in D. Thus $x=n/(B\delta)$ stays in a compact positive interval. This argument uses a minimum of the lower expression, which is itself a lower bound on the actual phasewise risk; it remains valid with unused budget.

\emph{Sharp lower coefficient.} Test $z=\delta^2y$ with bounded $y\ge0$. In G the Cauchy lower bound is
\[
 F+Ct+t\delta[Cx-Dy^r+y/x]+o(t\delta).
\]
In D, write the minimizing multiplier of the lower expression as $u=ht$; the same estimates keep $h$ in a compact positive interval. The expansion is
\[
 F+t(Fh+C/h)+t\delta[Cx/h-Dy^r+y/(hx)]+o(t\delta).
\]
Uniformity on the compact ranges follows by expansion of the denominators, $C(z)=C+O(\delta^2)$, and $1/(1-u)=1+u+O(t^2)$. The near-optimal upper bound forces $h\to v_D$ because $Fh+C/h$ has unique minimum $2\sqrt{FC}$ at $v_D$. Thus after dropping the nonnegative leading excess the D lower correction is at least $Cx/v_D-Dy^r+y/(v_Dx)+o(1)$. For each design choose the physical witness $y=(1/(rDvx))^{1/(r-1)}$, bounded by localization and independent of the minimizing multiplier. This proves the lower coefficient $L_v(x)$ of \eqref{eq:L} without a phase/multiplier interchange.

The unique positive minimizer satisfies $x^{2r-1}=1/(rDv C^{r-1})$, by differentiation of \eqref{eq:L}; the minimum is $K_v$. The strict minimum and compact localization force convergence of every optimum's normalized low count and yield \eqref{eq:count}--\eqref{eq:sharpD}. The high limiting fractions follow by equality in the leading Cauchy bound at $z=0$: each high mass is strictly positive, so leading-optimality forces each high count to be $\Omega(B)$; among limiting fractions with sum at most one, the unique minimum of $\sum p_i/\beta_i$ is $C$ with shares proportional to $\sqrt{p_i}$. In D the same assertion follows after minimizing $Fh+\sum p_i/(h\beta_i)$ over $h>0$. Integer rounding is already accounted for in the upper construction, while the lower bound allows unused budget. This completes the proof.
\end{proof}

\section{Interpretation and limitations}
Theorem \ref{thm:forbid} rules out unbounded Gaussian inactive counts and deterministic inactive powers above $1/2$ under the stated unshifted hypotheses. Theorem \ref{thm:realize} gives an infinite sequence of possible larger powers in the shifted repeated-frequency, odd-budget case, not an exhaustive classification. Theorem \ref{thm:physgap} quantifies why support selection in the high-order family can require large budgets before the fixed-model asymptotics become relevant. The regime is not uniform in $r$; arbitrarily high orders mean a sequence of different finite models, not infinitely many modes in one model.

\begin{center}
\begin{tabular}{rrrr}
\toprule
Contact order & Number of modes & G count exponent & D count exponent\\\midrule
4 & 3 & $2/3$ & $5/6$\\
6 & 5 & $4/5$ & $9/10$\\
8 & 7 & $6/7$ & $13/14$\\
$2r$ & $2r-1$ & $1-1/(2r-1)$ & $1-1/(4r-2)$\\\bottomrule
\end{tabular}
\end{center}
The coefficient $C_S$ and scalar recovery lemma rely on classical elementary inequalities and established optimal-recovery ideas. The intended contribution is their combination with the support equality analysis, signed-binomial rigidity, explicit support gap and sharp fractional allocation, rather than a new general optimal-recovery theory. Different prior/uncertainty sets, finite-horizon or adaptive sensing, arbitrary linear measurements, independent bounded errors per shot and detuning are outside the proven scope. No experimental validation, exact finite-budget deterministic solver, complete exponent spectrum or uniform joint limit is asserted.

\paragraph{Reproducibility and research status.} The separate research archive pins S01 and its ancestors, with an exact-rational finite audit for Proposition \ref{prop:finite7}. The S01 audit was freshly replayed with identical outputs. The all-order statements rely on the analytic proofs in this manuscript, not extrapolation of finite tests. Earlier mathematical scripts were not all replayed. The supplementary research archive is prepared separately; external availability is not asserted. OpenAI ChatGPT was used extensively for mathematical derivation, code, internal review and manuscript drafting. This manuscript is primarily AI-generated. The extent of human checking and understanding and contributor declarations are to be provided separately by the contributor. External expert review, comprehensive novelty assessment and formal verification remain open.

\end{document}